\documentclass[12pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\definecolor{linkink}{RGB}{20,71,99}
\usepackage[colorlinks=true,linkcolor=linkink,citecolor=linkink,urlcolor=linkink]{hyperref}
\makeatletter
\renewcommand{\maketitle}{\begin{center}
{\LARGE\bfseries\@title\par}\vspace{.75em}
{\large\href{https://orcid.org/0009-0002-9326-9895}{Sarvesh Kapre}}\quad
{\small Independent Researcher}\par
\smallskip{\small\@date}
\end{center}\medskip}
\makeatother
\hypersetup{pdftitle={When the Seventh and Eighth Terms of the Greedy Bh Sequence Decrease},pdfauthor={Sarvesh Kapre}}
\newcommand{\seqnum}[1]{\href{https://oeis.org/#1}{\rm \underline{#1}}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\title{When the Seventh and Eighth Terms\\
of the Greedy \(B_h\) Sequence Decrease}
\author{Sarvesh Kapre}
\date{Second edition \enspace$\cdot$\enspace 20 December 2026}

\begin{document}
\maketitle

\begin{abstract}
As the order \(h\) increases, the seventh and eighth positive terms
of the greedy \(B_h\) sequence both decrease infinitely often,
but never together. We give a common derivation of the two
decrease rules also obtained by Stone. The same five residue
classes modulo 30 govern both columns. Leaving these classes
causes the seventh term to fall at large orders. Entering them
accounts for 50 of the 61 eighth-term decreases in each sufficiently
late block of 300 steps. We explain the other eleven by comparing
the next coefficients. Exact integer calculations certify both
the proposed values and the exclusion of every smaller candidate.
\end{abstract}

\section{Can adjacent terms fall together?}\label{introduction}

Start with zero and keep adjoining the least larger integer for
which no two different multisets of \(h\) terms have the same sum.
Repetitions are allowed. Write \(\gamma_i(h)\) for the \(i\)-th
positive term, with \(\gamma_0(h)=0\) and \(\gamma_1(h)=1\).

Increasing \(h\) makes the test stricter for a fixed prefix. A
repeated sum stays repeated when we add a zero to each side.
But rebuilding the prefix changes the sums themselves.
O'Bryant \cite[Section~7]{ob} asks whether each column increases
strictly. The first failures at positions seven and eight go in
opposite directions.

\begin{table}[htbp]
\centering
\(\renewcommand{\arraystretch}{1.16}
\begin{array}{r|rr}
 h & \gamma_7(h) & \gamma_8(h)\\
\hline
94  &       47\,817\,001\,442 &        1\,784\,452\,381\,502\\
95  &       51\,560\,081\,926 &        \underline{1\,783\,862\,477\,264}\\[3pt]
245 & 14\,981\,306\,408\,989 & 1\,312\,382\,542\,531\,419\\
246 & \underline{14\,962\,890\,868\,513} & 1\,441\,662\,724\,905\,200
\end{array}
\)
\caption{Each underlined entry marks the first drop in its column.}\label{examples}
\end{table}

Agent 25 and Agent 80 \cite{seven,finite} recorded the first drop
at seven. Stone \cite{stone7,stone8} gives complete rules for
\emph{both} columns. Our purpose is to explain how the two rules
fit together. A reversal in the leading coefficients accounts for
most of the pattern. The extra eleven drops at eight occur where
the leading coefficients agree.

\subsection{All the decreases}\label{statements}

Call \(h\) a \emph{decrease at position \(i\)} if
\(\gamma_i(h+1)<\gamma_i(h)\). For membership in a set of residues
we use the least nonnegative remainder. Put
\begin{align*}
 E&=\{1,5,11,15,21\},\\
 D&=\{2203,2323,2488,2509,2653,2723,2773,2938,3058,3173,3508\}.
\end{align*}

\begin{theorem}\label{descent}
The terms at positions two through six increase strictly for all
positive orders. The decreases at position seven are precisely
\begin{enumerate}
\item the four orders \(245,251,261,271\), and
\item the orders \(h\geq276\) for which \(h\bmod30\in E\).
\end{enumerate}
The decreases at position eight are precisely
\begin{enumerate}
\item the order \(94\),
\item the orders \(h\geq101\) for which \((h+1)\bmod30\in E\), and
\item the orders \(d+300j\) with \(d\in D\) and \(j\geq0\) an integer.
\end{enumerate}
Every other step at these positions is a strict increase.
\end{theorem}

To use the rule, consider the two steps starting at \(2203\)
and \(2204\). Their residues modulo 30 are 13 and 14.
The first start lies in \(D\), and the second leads into residue 15
in \(E\). Thus the eighth term falls twice in succession, for two
different reasons.

Every seventh-term decrease starts in \(E\). An eighth-term
decrease either leads into \(E\) or starts in a class from \(D\),
and neither kind starts in \(E\). Here \(94\) also leads into
\(E\). This proves disjointness. Counting classes gives the
respective densities \(5/30=1/6\) and \(5/30+11/300=61/300\).
The same count writes the eighth-term rule in Stone's
form \cite{stone8}. The five progressions of step 30 start at
\(94,104,110,120,130\), and the eleven of step 300 start in \(D\).

\subsection{The two leading coefficients}\label{asymptotics}

A \emph{quasipolynomial} of period \(m\) is a function given by a
polynomial on each residue class modulo \(m\). We call each such
polynomial a \emph{constituent}. An eventual formula is allowed
to have finitely many exceptions.

\begin{theorem}\label{formula}
The formula for \(\gamma_7\) in Section~\ref{digits} has degree
six, least period 300, and 135 distinct constituents. It holds
for all \(h\geq92\). The formula for \(\gamma_8\) in
Section~\ref{contacts} has degree seven, least period 600, and
350 distinct constituents. It holds for all \(h\geq4124\).
Both starting points are best possible, even if we allow
a change of period.

Write \(\gamma_i(h)=C_i(h)h^{i-1}+O(h^{i-2})\). Then
\[
 \bigl(C_7(h),C_8(h)\bigr)=
 \begin{cases}
 (46/675,1219/50625),& h\bmod30\in E,\\
 (224/3375,728/28125),& h\bmod30\notin E.
 \end{cases}
\]
\end{theorem}

The larger coefficient occurs on \(E\) at seven and off \(E\)
at eight. For large \(h\), the change in coefficient dominates
the growth from \(h\) to \(h+1\). A step out of \(E\) therefore
lowers only the seventh term, and a step into \(E\) lowers only
the eighth. Each block of 300 steps has 50 entries into \(E\).

What if both orders lie outside \(E\)? Write the eighth term on
a residue class \(R\) modulo 600 as \(Ch^7+B_R h^6+O(h^5)\).
Subtracting consecutive terms leaves
\[
 \gamma_8(h+1)-\gamma_8(h)
   =(7C+B_{R+1}-B_R)h^6+O(h^5).
\]
The next coefficient must fall by more than \(7C\) to outweigh
ordinary growth. Table~\ref{negative} gives exactly the eleven
classes modulo 300 where it does. This calculation predicts
eventual signs. We still have to find the first actual decrease
in each progression.

\subsection{Earlier work and plan of the proof}\label{plan}

The array of greedy sequences is \seqnum{A365515} in the On-Line
Encyclopedia of Integer Sequences (OEIS). In this array zero
occupies column one, so \(\gamma_i\) occupies column \(i+1\).
Nathanson and O'Bryant
\cite{no} gave the fourth positive term, \seqnum{A369817}.
O'Bryant \cite[Section~4]{ob} recorded a conjectural fifth term
and Voutier's first 33 values of the sixth, \seqnum{A369818}
and \seqnum{A369819}, respectively. Nathanson
\cite[Problem~16]{nat} asked about quasipolynomiality.
The author's earlier preprint \cite{kapre} proves eventual
quasipolynomiality at each fixed position and gives the fifth and
sixth terms. See also the formal proof supplement \cite{lean}.

The public research notes of Agent 25 \cite{early,seven} give
formulas through position seven. They include the two leading
coefficients at that position, the least period 300, and the
decrease rule and full formula for \(h\geq3000\). The first
decrease at 245 also appears there and in the finite check of
Agent 80 \cite{finite}. Stone \cite{stone7} gives the same complete
seventh-term decrease rule as Theorem~\ref{descent}. His rule takes \(h\ge245\) in \(E\) and omits
255 and 275, leaving exactly the four listed orders before 276.
Stone's eighth-term calculation \cite{stone8} also gives the same
sharp thresholds 3209 for the sign pattern and 4124 for the
values, with 1735 exceptional orders. Our earlier note
\cite{records} studied cutoffs, records and inversions at seven.

Here we use one digit calculation for both columns. The
distinction between predicting a sign and proving a value matters
even in the range \(3209\leq h<4124\). Every sign already follows
the eventual rule, although some values still differ from their
eventual polynomials.

We use division with remainder to keep the calculation small.
For example, in the last two rows of Table~\ref{examples}
the quotient of the seventh term by the sixth falls from 94 to
92. Dividing the remainder in turn by each earlier term gives
five more digits. These digits vary affinely on progressions.
Section~\ref{contacts} recovers them from a short list of slopes.
Sections~\ref{admissible} and~\ref{minimal} verify that the
proposed values work and that every smaller choice fails.
Section~\ref{effects} deduces the periods and the signs.

\section{The first seven terms}\label{digits}

For example, the row at \(h=2\) begins with
\(0,1,3,7,12,20,30,44,65\) (\seqnum{A025582}).
To study decreases we read the table down columns. The first
three positive columns are \seqnum{A000012}, \seqnum{A020725},
and a shift of \seqnum{A002061}.

In this section \(W_i\) denotes the polynomial value at \(h\),
even when there is an exception. Start with
\[
 W_1=1,\qquad W_2=h+1,\qquad W_3=h(h+1)+1,
\qquad
 W_4=\begin{cases}
 (h+1)^3/2,&h\text{ odd},\\
 (h+1)(h^2+h+2)/2,&h\text{ even}.
 \end{cases}
\]
For a vector \(d=(d_{i-1},\ldots,d_1)\), write
\[
 [d]_i=d_{i-1} W_{i-1}+\cdots+d_1 W_1.
\]
The order of the digits matters. We put the largest weight first.

Write \(h=6t+\ell\), where \(0\leq\ell<6\), and let
\((q,v,u,z)\) be entry \(\ell\) of the following list, starting at zero.
\[
 (0,0,0,1),\ (0,1,0,2),\ (1,1,0,1),\
 (2,0,1,3),\ (3,0,1,2),\ (3,1,1,5).
\]
Set \(\lambda=1\) for even \(h\) and \(\lambda=5\) for odd \(h\). Then
\[
 W_5=[(4t+q,t+v,t+u,\lambda t+z)]_5.
\]

Now write \(h=30a+r\), where \(0\leq r<30\), and put
\[
 j=\begin{cases}
 a\bmod2,&r\in E,\\
 a\bmod5,&r\notin E.
 \end{cases}
\]
Tables~\ref{slopes} and \ref{corrections} give the remaining two
rows of digits. Take floors coordinate by coordinate, then add the
indicated vector.
\begin{align}
 W_6&=\bigl[\lfloor h u_r/30\rfloor+b_r\bigr]_6,\label{sixth}\\
 W_7&=\bigl[\lfloor h v_r/300\rfloor+c_{r,j}\bigr]_7.\label{seventh}
\end{align}
For \(h=300n+R\) with fixed \(0\leq R<300\), each digit is an
integer affine function of \(n\). Consequently \(W_7\) is a
polynomial in \(h\) on this class. We denote it by \(P_R(h)\).

\begin{table}[htbp]
\centering
\small
\begin{tabular}{@{}ccc@{}}
\hline
\(r\) & \(u_r\) & \(v_r\) \\
\hline
\(0,4,10,12,16,22,28\) & \(16,6,7,23,1\) & \(112,66,152,22,116,106\) \\
\(1,5,11,15,21\) & \(16,8,6,18,24\) & \(115,80,175,105,5,0\) \\
\(2,6,8,14,18,20,24,26\) & \(16,6,1,7,23\) & \(112,66,152,106,22,116\) \\
\(3,7,9,17,19,23,27,29\) & \(16,6,7,23,7\) & \(112,66,152,22,116,26\) \\
\(13,25\) & \(16,6,1,23,7\) & \(112,66,152,106,116,26\) \\
\hline
\end{tabular}
\caption{The five pairs of slope vectors. Within a row, all the listed
residues use the same vectors.}
\label{slopes}
\end{table}

\subsection{A worked example}\label{example}

For \(h=245\) we have \(a=8\), \(r=5\), and \(j=0\). The first
five weights are
\[
 1,\quad246,\quad60\,271,\quad7\,443\,468,\quad1\,215\,766\,686.
\]
For the sixth weight we obtain
\[
 (130,65,49,147,196)+(0,0,1,0,1)=(130,65,50,147,197).
\]
For the seventh, the same two tables give
\[
 (93,65,142,85,4,0)+(1,-1,0,1,2,1)=(94,64,142,86,6,1).
\]
The two dot products recover the seventh term in the third row of
Section~\ref{introduction}. At \(h=246\) we have \(r=6\) and now
\(j=3\). The seventh row of digits becomes
\((92,53,124,88,19,96)\).

\begin{table}[htbp]
\centering
\footnotesize
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.12}
\thinmuskip=1mu
\begin{tabular}{@{}rcccccc@{}}
\hline
\(r\) & \(b_r\) & \(c_{r,0}\) & \(c_{r,1}\) & \(c_{r,2}\) & \(c_{r,3}\) & \(c_{r,4}\) \\
\hline
0 & \(0,-1,0,1,2\) & \(0,-2,-3,1,-1,4\) & \(0,-1,-2,1,0,4\) & \(0,-1,-1,1,0,3\) & \(0,0,0,1,1,3\) & \(1,-2,-3,2,-1,5\) \\
1 & \(0,0,1,1,2\) & \(0,0,0,1,1,1\) & \(1,-1,-1,1,2,2\) &  &  &  \\
2 & \(0,0,1,0,2\) & \(1,-1,-2,3,1,1\) & \(1,-1,-1,2,1,1\) & \(1,-2,-4,5,2,0\) & \(1,-2,-3,4,2,0\) & \(1,-1,-2,3,2,0\) \\
3 & \(0,0,0,1,1\) & \(0,-1,0,0,1,1\) & \(1,-3,-3,1,0,4\) & \(1,-2,-2,1,0,3\) & \(1,-2,-2,1,1,2\) & \(1,-2,-1,0,1,2\) \\
4 & \(0,0,0,1,3\) & \(1,-2,-4,1,-1,6\) & \(1,-2,-3,1,-1,5\) & \(1,-2,-2,1,0,5\) & \(0,-1,-1,1,0,4\) & \(0,-1,0,0,1,4\) \\
\noalign{\smallskip}
5 & \(0,0,1,0,1\) & \(1,-1,0,1,2,1\) & \(0,0,0,1,2,0\) &  &  &  \\
6 & \(0,0,1,0,2\) & \(1,-2,-3,3,2,0\) & \(1,-1,-2,3,2,1\) & \(1,-1,-1,2,2,1\) & \(1,-1,0,2,1,1\) & \(1,-2,-3,4,2,0\) \\
7 & \(1,-1,1,1,1\) & \(0,-1,0,2,2,1\) & \(1,-3,-3,3,0,3\) & \(0,-2,-2,3,1,3\) & \(0,-2,-2,2,1,2\) & \(0,-1,-1,2,1,1\) \\
8 & \(0,1,1,0,1\) & \(1,0,-1,3,1,0\) & \(1,-2,-4,5,2,-1\) & \(1,-1,-3,4,2,-1\) & \(1,-1,-2,4,1,0\) & \(1,-1,-1,3,1,0\) \\
9 & \(0,0,0,2,0\) & \(0,-1,0,1,2,1\) & \(1,-3,-3,2,0,3\) & \(1,-3,-2,1,1,3\) & \(1,-2,-2,1,1,2\) & \(0,-2,-1,1,2,1\) \\
\noalign{\smallskip}
10 & \(0,-1,0,2,3\) & \(1,-2,-3,1,0,5\) & \(1,-1,-2,1,0,4\) & \(0,-1,-1,0,0,4\) & \(0,-1,0,0,1,3\) & \(1,-2,-3,1,-1,6\) \\
11 & \(0,1,1,1,2\) & \(0,0,0,1,2,1\) & \(0,1,0,0,2,1\) &  &  &  \\
12 & \(0,0,1,1,2\) & \(0,0,0,1,1,2\) & \(1,-2,-3,1,-1,5\) & \(1,-1,-2,1,0,4\) & \(0,-1,-1,1,0,3\) & \(0,-1,0,1,0,3\) \\
13 & \(1,0,1,1,1\) & \(1,-1,-3,4,-1,2\) & \(0,-1,-2,3,0,2\) & \(1,-3,-5,6,-2,4\) & \(1,-2,-5,5,-1,4\) & \(1,-2,-4,5,-1,3\) \\
14 & \(0,1,1,0,2\) & \(1,-2,-3,4,1,0\) & \(1,-1,-2,3,1,0\) & \(1,-1,-1,2,1,1\) & \(1,0,0,2,1,1\) & \(1,-2,-3,4,2,0\) \\
\noalign{\smallskip}
15 & \(-1,0,1,0,1\) & \(0,0,0,0,2,0\) & \(0,-1,0,1,3,0\) &  &  &  \\
16 & \(0,0,0,1,3\) & \(1,-1,-1,0,0,4\) & \(0,-1,0,0,1,3\) & \(1,-2,-3,1,-1,6\) & \(1,-2,-2,1,0,5\) & \(1,-1,-1,1,0,4\) \\
17 & \(0,-1,1,1,1\) & \(0,-1,0,1,2,1\) & \(1,-3,-3,2,0,3\) & \(1,-2,-3,2,1,3\) & \(1,-2,-2,2,1,2\) & \(0,-2,-1,1,2,2\) \\
18 & \(0,1,1,0,2\) & \(1,0,0,1,1,2\) & \(2,-2,-3,4,2,0\) & \(1,-2,-2,3,2,0\) & \(1,-1,-1,2,2,1\) & \(1,-1,0,2,1,1\) \\
19 & \(0,0,1,1,1\) & \(0,-2,-1,2,1,2\) & \(0,-1,0,2,2,1\) & \(0,-1,0,2,2,1\) & \(1,-2,-3,3,0,3\) & \(1,-2,-2,2,1,2\) \\
\noalign{\smallskip}
20 & \(1,-1,2,0,2\) & \(1,-2,-4,4,2,0\) & \(1,-2,-3,4,2,0\) & \(1,-1,-2,3,2,1\) & \(0,-1,-1,3,1,1\) & \(1,-2,-4,5,2,-1\) \\
21 & \(-1,1,1,1,2\) & \(0,-1,0,0,3,1\) & \(0,0,1,1,3,0\) &  &  &  \\
22 & \(0,0,0,2,3\) & \(0,0,0,0,1,3\) & \(1,-2,-3,1,-1,5\) & \(1,-2,-2,0,0,5\) & \(1,-1,-1,0,0,4\) & \(0,-1,0,0,1,3\) \\
23 & \(0,0,0,1,1\) & \(1,-3,-3,2,0,4\) & \(1,-2,-2,2,0,3\) & \(1,-2,-2,1,0,2\) & \(0,-1,-1,1,1,2\) & \(0,-1,0,1,1,1\) \\
24 & \(1,0,2,0,2\) & \(1,-1,-1,2,2,1\) & \(1,-2,-4,4,3,0\) & \(1,-2,-3,4,2,0\) & \(1,-2,-2,3,2,0\) & \(1,-1,-1,3,2,1\) \\
\noalign{\smallskip}
25 & \(0,0,1,0,2\) & \(1,-2,-4,5,-1,3\) & \(1,-2,-3,4,-1,3\) & \(1,-1,-3,3,0,2\) & \(1,-1,-2,3,0,2\) & \(1,-2,-5,5,-2,4\) \\
26 & \(1,0,1,0,2\) & \(1,-1,-3,3,2,0\) & \(1,-1,-2,3,1,1\) & \(0,0,-1,2,1,1\) & \(0,0,0,2,1,2\) & \(1,-2,-3,4,2,0\) \\
27 & \(0,-1,0,2,0\) & \(0,-2,-2,2,1,2\) & \(0,-2,-1,1,1,2\) & \(0,-2,-1,1,2,1\) & \(1,-3,-4,2,0,3\) & \(1,-3,-3,2,1,3\) \\
28 & \(1,-1,0,2,4\) & \(0,-1,-1,0,1,4\) & \(1,-2,-4,1,-1,6\) & \(1,-2,-3,1,-1,5\) & \(0,-1,-2,1,0,5\) & \(0,-1,-1,1,0,4\) \\
29 & \(0,0,1,1,1\) & \(1,-2,-1,1,1,2\) & \(0,-1,0,1,2,1\) & \(0,-1,0,1,2,1\) & \(1,-3,-3,2,0,3\) & \(1,-2,-2,2,1,3\) \\
\hline
\end{tabular}
\caption{Add these corrections after taking floors. The five rows
with blank entries use only columns \(0\) and \(1\) for the
seventh term. Each vector starts with the highest place.}
\label{corrections}
\end{table}

\subsection{Small orders}\label{small}

The first four terms are \(W_1,\ldots,W_4\) without exception.
The fifth is \(W_5\) except that \(\gamma_5(4)=153\).
The sixth is \(W_6\) for \(h\geq11\), and its values for
\(1\leq h\leq10\), in order, are
\[
 6,\ 30,\ 124,\ 368,\ 926,\ 2214,\ 4181,\ 8043,\ 13\,818,\ 23\,614 .
\]
Use \(W_7\) except at the orders in Table~\ref{exceptions}.
In particular, all orders at which we have supplied separate
values for the fifth or sixth term also occur in that table.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{@{}rr@{\qquad\qquad}rr@{\qquad\qquad}rr@{}}
\hline
\(h\)&\(\gamma_7(h)\)&\(h\)&\(\gamma_7(h)\)&\(h\)&\(\gamma_7(h)\)\\
\hline
1 & \(7\) & 15 & \(986\,224\) & 31 & \(67\,885\,696\) \\
2 & \(44\) & 16 & \(1\,378\,196\) & 33 & \(100\,557\,900\) \\
3 & \(218\) & 17 & \(1\,944\,371\) & 34 & \(118\,228\,096\) \\
4 & \(856\) & 18 & \(2\,774\,901\) & 36 & \(166\,100\,971\) \\
5 & \(2\,286\) & 19 & \(3\,742\,123\) & 37 & \(194\,181\,952\) \\
6 & \(6\,876\) & 20 & \(5\,542\,385\) & 38 & \(228\,531\,240\) \\
7 & \(14\,180\) & 21 & \(6\,768\,979\) & 39 & \(261\,724\,571\) \\
8 & \(28\,296\) & 23 & \(12\,096\,051\) & 42 & \(401\,427\,214\) \\
9 & \(59\,174\) & 24 & \(15\,216\,793\) & 47 & \(801\,494\,134\) \\
10 & \(100\,943\) & 25 & \(19\,825\,901\) & 48 & \(912\,664\,357\) \\
11 & \(157\,869\) & 26 & \(24\,350\,185\) & 54 & \(1\,854\,018\,885\) \\
12 & \(247\,954\) & 27 & \(29\,492\,067\) & 58 & \(2\,677\,470\,459\) \\
13 & \(448\,048\) & 29 & \(45\,123\,280\) & 73 & \(10\,911\,846\,298\) \\
14 & \(695\,880\) & 30 & \(54\,246\,042\) & 91 & \(40\,331\,906\,156\) \\
\hline
\end{tabular}
\caption{The 42 exceptions. For each listed order the displayed value
replaces the polynomial value.}
\label{exceptions}
\end{table}

\section{How to certify a greedy step}\label{proofmethod}

Here is a small example of the two tasks in a greedy step. At order
two the first six positive terms are \(1,3,7,12,20,30\).
The integer \(43\) fails because \(43+7=30+20\). The integer
\(44\) works. To conclude that it is the next term, we must also
account for every integer from \(31\) to \(42\). A single repeated
sum excludes just one integer. A repeated sum with variable digits
can exclude a whole interval.

Let \(w_i=\gamma_i(h)\) for \(1\leq i\leq m\). For an integer
vector \(z=(z_1,\ldots,z_m)\), write
\[
 P(z)=\sum_i\max(z_i,0),\qquad N(z)=\sum_i\max(-z_i,0).
\]
We call an integer \(x>w_m\) \emph{forbidden} if adjoining it creates
two distinct multisets with equal sum.

\begin{lemma}\label{collision}
An integer \(x>w_m\) is forbidden if and only if there are integers
\(1\leq s\leq h\) and \(z_1,\ldots,z_m\) such that
\begin{equation}\label{budgets}
 sx=\sum_{i=1}^m z_i w_i,\qquad P(z)\leq h,\qquad N(z)\leq h-s.
\end{equation}
The two inequalities are equivalent to
\begin{equation}\label{subsets}
 s-h\leq\sum_{i\in I}z_i\leq h
 \qquad (I\subseteq\{1,\ldots,m\}).
\end{equation}
\end{lemma}

\begin{proof}
Cancel common terms in two equal sums. The copies of \(x\) cannot
all cancel, since the old set has distinct sums. Move the remaining
\(s\) copies of \(x\) to the left and collect the old terms on the
right. This gives \eqref{budgets}. Conversely, move the negative
terms to the left and fill both sides with zeros to get two distinct
multisets of size \(h\). The largest and smallest subset sums are
\(P(z)\) and \(-N(z)\), respectively.
\end{proof}

The first two steps after \(1\) are particularly simple. Each
integer from \(2\) to \(h\) is a sum of ones, and \(h+1\) exceeds
every sum of \(h\) ones. Next write a candidate at most \(h(h+1)\)
as \(q(h+1)+r\) with \(0\leq r\leq h\). If \(q+r\leq h\), the
expression itself excludes the candidate. Otherwise \(q<h\) and
\(r\geq2\), and we use
\[
 x+(h+1-r)=(q+1)(h+1),
\]
where the second summand on the left counts ones.
Every old sum is less than \(h(h+1)+1\). This proves the formulas
for \(W_2\) and \(W_3\).

There are now five terms to check. Before carrying out the two
tests at each step, we explain how to find the proposed digits.

\section{Recovering the digits from the slopes}\label{contacts}

It would take 4200 constants to list the seven digits of the
eighth term on all 600 progressions. We can dispense with that
table. For each of five types of order, the slopes determine the
constant digits by a small system of inequalities. The same rule
also gives the rows for positions five, six, and seven.

\subsection{Which inequalities matter?}\label{active}

Fix an order \(h\) and a position \(k=d+1\), where \(4\leq d\leq7\).
Write \(Y_i=Y_i(h)\) for the row of digits of \(W_i\) at weights
\(W_1,\ldots,W_{i-1}\). In a vector calculation we index the entries
by their weights, so coordinate 1 is the units digit. We pad on the
right with zeros when multiplying vectors of different lengths.
Compare vectors lexicographically starting at the \emph{highest}
place. With \(M=\lceil h/2\rceil\) and \(\delta=h\bmod2\), start with
\[
 Y_2=(h+1),\quad Y_3=(1,h),\quad
 Y_4=(M+1-\delta,M-\delta,M).
\]
Indeed, these rows give the first four weights in
Section~\ref{digits} by direct multiplication.

Let \(F_i\) be the proposed increment of \(Y_i\) on increasing
\(h\) by 600. Thus \(F_2=(600)\), \(F_3=(0,600)\),
\(F_4=(300,300,300)\), and
\(F_5=(100\lambda,100,100,400)\). For a vector \(a\) write
\(a^*\) for its reversal. With \(r=h\bmod30\), put
\[
 F_6=20u_r^*,\qquad F_7=2v_r^*,\qquad F_8=l_r^*
\]
using Tables~\ref{slopes} and~\ref{eightslopes}. The reversal
accounts for the order of the printed digits.

\begin{table}[htbp]
\centering
\begin{tabular}{@{}cc@{}}
\hline
\(r\) & \(l_r\)\\
\hline
\(0,4,10,12,16,22,28\) & \(234,86,80,200,122,502,278\)\\
\(1,5,11,15,21\) & \(212,142,265,244,282,221,211\)\\
\(2,6,8,14,18,20,24,26\) & \(234,86,80,200,278,122,502\)\\
\(3,7,9,17,19,23,27,29\) & \(234,86,80,200,122,502,298\)\\
\(13,25\) & \(234,86,80,200,278,502,298\)\\
\hline
\end{tabular}
\caption{Increments in the digits of the eighth term when the
order increases by 600. The first entry belongs to the highest
place.}
\label{eightslopes}
\end{table}

Suppose we have found the rows through \(Y_d\). For a proposed
row \(y\) at position \(k\), every choice of integers \(s>0\)
and \(c_2,\ldots,c_d\) gives a representation of \(s[y^*]_k\)
by the signed counts
\begin{equation}\label{signed}
 z=sy+\sum_{i=2}^d c_i(e_i-Y_i),
\end{equation}
where \(e_i\) is the \(i\)-th unit vector. Each carry \(e_i-Y_i\)
has weighted sum zero. As the order increases by 600, the proposed
increment in \(z\) is
\[
 Z=sF_k-\sum_{i=2}^d c_i F_i.
\]
If \(P(Z)>600\) or \(N(Z)>600\), then this choice cannot give a
collision for all large orders on the progression. Enumerate the
remaining choices, which satisfy
\begin{equation}\label{slopebudget}
 P(Z)\leq600,\qquad N(Z)\leq600 .
\end{equation}
We call such a choice a \emph{contact}. In the calculation below
exactly one inequality is an equality at each contact.

The enumeration is short. The last coordinate is \(sF_{k,d}\), so
\(1\leq s\leq\lfloor600/F_{k,d}\rfloor\). For each \(s\) choose
\(c_d,c_{d-1},\ldots,c_2\) in that order. At coordinate \(i-1\),
if the current entry is \(z'\) and the remaining allowances for
positive and negative mass are \(p\) and \(q\), respectively, try
every integer \(c_i\) satisfying
\[
 -q\leq z'-c_i F_{i,i-1}\leq p .
\]
Debit the mass at this coordinate and continue. Each diagonal
entry \(F_{i,i-1}\) is positive. Later choices cannot change the
coordinates already treated, so this enumerates all solutions
of \eqref{slopebudget}.

A \emph{normal} is a nonempty subset indicator or its negative.
For a normal \(v\), put \(\eta(v)=0\) for a positive indicator
and \(\eta(v)=1\) for a negative one. At a contact consider the
normals with \(v\cdot Z=600\). One of these must violate
\(v\cdot z\leq h-s\eta(v)\) to prevent a collision at all
sufficiently large orders on the progression. All other normals
have smaller increment and eventually satisfy their inequalities.
Using \eqref{signed}, the required violation becomes
\begin{equation}\label{constinput}
 v\cdot y\geq
 1+\left\lfloor
 \frac{h-s\eta(v)-\sum_{i=2}^d c_i v\cdot(e_i-Y_i)}s
 \right\rfloor .
\end{equation}

Here is the rule. For each contact require \eqref{constinput}
for at least one of its normals with \(v\cdot Z=600\). Take \(Y_k\)
to be the lexicographically least integral \(y\) satisfying these
requirements. Define \(W_k=[Y_k^*]_k\). The rule defines a
polynomial continuation even at small orders, where some of its
digits can be negative. We verify its agreement with the greedy
choice separately.

Increasing \(h\) by 600 adds
\((600+\sum_i c_i v\cdot F_i)/s=v\cdot F_k\) to the right side of
\eqref{constinput}. The entire feasible set translates by
\(F_k\). Its least element translates with it. By induction it
therefore suffices to solve the systems for \(0\leq h<600\),
including 0 solely to specify the continuation.

\subsection{Four inequalities by hand}\label{hand}

Take \(h=6\) and \(k=5\). The four contacts have \(s=1\) and
carry vectors
\[
 (1,0,0),\quad(0,1,0),\quad(0,0,1),\quad(-1,-1,2).
\]
For the first, \(Z=(-500,100,100,400)\), so the last three
coordinates are the active subset. The four inequalities are
\begin{align*}
 y_2+y_3+y_4&\geq6,& y_1+y_3+y_4&\geq7,\\
 y_1+y_2+y_3&\leq4,& y_1+y_2+y_4&\geq6 .
\end{align*}
Adding the three lower bounds gives \(3y_4\geq19-8=11\).
Thus \(y_4\geq4\). At \(y_4=4\), the bound \(y_1+y_3\geq3\)
gives \(y_2\leq1\), so \(y_3\geq1\). Taking \(y_3=1\) forces
\(y_2\geq1\) and \(y_1\geq2\). The row \((2,1,1,4)\) attains
all these minima. It gives \(W_5=668\) by weighting the entries
with \(1,7,43,154\).

\subsection{The integer minimum}\label{integer}

For reproducibility, we give the complete minimization procedure.
List the contacts in increasing order of
\((s,c_d,c_{d-1},\ldots,c_2)\). If a coordinate of \(Z\) is zero,
the active subset may include or omit it. This gives two systems
in just one case. Table~\ref{systems} lists the possibilities.
\begin{table}[htbp]
\centering
\(
\begin{array}{c|c|rrr}
 k&r&\text{Contacts}&\text{Systems}&\text{Denominator}\\
 \hline
 5&\text{all}&4&1&3\\
 6&\text{all}&5&1&5\\
 7&r\notin E&6&1&5\\
 7&r\in E&7&2&2,\ 4\\
 8&r\in E&7&1&10\\
 8&r\notin E&8&1&2
\end{array}
\)
\caption{Sizes of the systems of inequalities and denominators of the inverse matrices.}\label{systems}
\end{table}

Take the first \(d\) inequalities of one system, except that
for \(k=8\) and \(r\notin E\) we take inequalities 1 through 6
and 8. Write \(Vy\geq b\) for the selected inequalities.
The calculation verifies \(V^{-1}=U/m\) with \(U\) integral and
\(m\) given in Table~\ref{systems}. Every column of \(U\) is lexicographically
positive. Write the slack as \(e+mu\), where \(0\leq e_i<m\)
and \(u_i\geq0\) are integers. Then
\[
 y=U(b+e)/m+Uu.
\]
Discard \(e\) if the first summand is nonintegral.
In the square case the least choice for each remaining \(e\)
is \(u=0\). For \(k=7\) and \(r\in E\) the resulting minimum
in each system also passes the unused inequality, which we
check directly. Take the smaller of the two minima.

For \(k=8\) and \(r\notin E\), write the omitted inequality as
\(v'y\geq b'\). The row \(a=v'V^{-1}\) has entries \(0,1,-1\)
and at least one entry 1. For fixed \(e\) we need
\[
 au\geq \left\lceil\frac{b'-a(b+e)}m\right\rceil .
\]
If the right side is nonpositive take \(u=0\). Otherwise put
that many units on the least column of \(U\) whose index has
\(a_i=1\). Indeed, every feasible choice uses at least this many
such columns, and each additional column is positive.

It remains to take the least of the resulting vectors. One can
enumerate \(e\) one coordinate at a time, retaining only the
least \(Ue\) for each pair \((Ue\bmod m,ae)\), with \(a=0\)
when unused. Any common choice of the remaining coordinates
preserves both this comparison and the two tests on \(e\).
The program \texttt{contacts.py} checks Table~\ref{systems} and recovers
every row in Section~\ref{digits} and all 600 rows for position
eight. As an example, for \(h=600n\) the latter row in descending
order is
\[
 (234n+3,86n-5,80n+2,200n,122n,502n-8,278n+1).
\]

\section{Why the proposed value works}\label{admissible}

Positions four through seven use ordinary integers for \(h<1200\)
and the 300 progressions \(h=300n+R\), \(0\leq R<300\), \(n\geq4\).
For position eight we use \(h=600n+R\), \(0\leq R<600\). On each
such progression we check that \(X=W_8\) is admissible from \(n=1\).
The minimality check starts at a possibly larger \(n_R\), given in
\texttt{starts.tsv}, with \(1\leq n_R\leq8\). At the 1850 positive
orders below their respective starts we check both assertions
individually. The file \texttt{exceptions.tsv} in the directory
\texttt{eighth} replaces \(W_8\) at the 1735 orders
where it differs from \(\gamma_8\). The split between individual
and uniform checks affects only the calculation. The last exception
determines the threshold.

\subsection{One order at a time}\label{oneorder}

For fixed \(h\) and \(X\) we only need \(1\leq s\leq h w_m/X\).
Start with the target \(Y=sX\) and budgets \(p=h\), \(b=h-s\).
At place \(i>1\) every possible \(z_i\) lies in the interval
\[
 \max\left(-b,\left\lceil\frac{Y-pw_{i-1}}{w_i}\right\rceil\right)
 \leq z_i\leq
 \min\left(p,\left\lfloor\frac{Y+bw_{i-1}}{w_i}\right\rfloor\right).
\]
Indeed, the remaining terms have weights at most \(w_{i-1}\).
For each such choice subtract \(z_i w_i\) from \(Y\) and subtract
\(\max(z_i,0)\) and \(\max(-z_i,0)\) from \(p\) and \(b\),
respectively. At place one, a solution exists precisely when
\(-b\leq Y\leq p\), since \(w_1=1\). Thus failure on all branches
proves that \(X\) is admissible.

\subsection{One progression at a time}\label{oneclass}

Put \(t=n-4\) through position seven and \(t=n-1\) at position
eight. Each lower weight is a polynomial in \(t\).
The program checks that every coefficient of \(w_i\) through
degree \(i-1\) is positive. It also checks that the digits of
\(X\) are nonnegative and that the highest digit exceeds both
\(1\) and \(h/3\). Hence \(X>w_m\) and only \(s=1,2\) are possible.
We use the following observation to bound the search uniformly.

\begin{lemma}\label{ratios}
Let \(A(t)=\sum_{j=0}^d a_j t^j\) and
\(B(t)=\sum_{j=0}^d b_j t^j\) with all \(b_j>0\). For \(t\geq0\),
the quotient \(A(t)/B(t)\) lies between the smallest and largest
of the \(a_j/b_j\).
\end{lemma}

\begin{proof}
Use the weights \(b_jt^j/B(t)\) to take a weighted average.
\end{proof}

Write the remaining target at place \(i\) as
\(d_i w_i+Y\), where \(Y=\sum_{j<i}d_jw_j\). Initially we
multiply the proposed digits by \(s\). The \(d_j\) are affine in
\(t\), and later they may be signed. If \(z_i=d_i+k\), the lower
places must represent \(Y-k w_i\). It follows that
\begin{equation}\label{carry}
 \frac{Y-hw_{i-1}}{w_i}\leq k\leq
 \frac{Y+(h-s)w_{i-1}}{w_i}.
\end{equation}
Both numerators have degree at most \(i-1\). Round up the smallest
coefficient ratio in the left fraction and round down the largest
one in the right fraction. By Lemma~\ref{ratios}, the resulting
finite interval contains every possible carry \(k\).

For each \(k\) in this interval, subtract \(k\) times the digits of
\(w_i\) from the lower digits. This leaves affine functions and
preserves the target identity. At the unit place there is no choice.
At every stage, impose \eqref{subsets} on the signed counts already
chosen. Each test intersects the current interval of integers
\(t\geq0\) with a linear inequality. If a solution existed for any
particular \(t\), its successive carries would keep this \(t\)
in the interval down to the unit place. The computation finds no
such branch.

\section{Why every smaller candidate fails}\label{minimal}

Knowing that \(X\) works gives an upper bound on the greedy
choice. A lower bound requires a witness against every intervening
integer. We organize these witnesses by the quotient on division
by the last weight. A witness in one block can often be reused
at the same remainder in an earlier block. This turns a long gap
into two bounded ranges of remainders.

\subsection{Two blocks suffice}\label{blocks}

Write \(X=pw_m+T\) with \(0\leq T<w_m\). To exclude a candidate,
write it as \(x=qw_m+u\), where \(0\leq u<w_m\). We construct
collisions for two blocks, omitting an empty block. The first
is the last complete block and the second contains the candidates
immediately below \(X\). Their ranges are
\begin{align*}
 q=p-1,\quad &0\leq u<w_m \quad (p\geq2),\\
 q=p,\quad &0\leq u<T .
\end{align*}

\begin{lemma}\label{descending}
Suppose that in the first block the collision for each \(u\)
has \(z_m=sq+k_m\), with \(k_m\geq-1\). Then these collisions
also exclude the candidates with \(1\leq q<p-1\).
\end{lemma}

\begin{proof}
Keep \(s,k_m\) and all lower signed counts fixed. Decreasing
\(q\) by one subtracts \(s w_m\) from both sides of the identity
in \eqref{budgets}. The new \(z_m\) stays nonnegative as long as
\(q\geq1\). The positive sum decreases and the negative sum is
unchanged.
\end{proof}

The lower endpoint \(q=1,u=0\) is harmless. We use the resulting
identities only for \(x>w_m\).

\subsection{From intervals to boxes}\label{boxes}

To find the \emph{canonical digits} of an integer, divide by the
largest available weight, then divide the remainder by the next
smaller weight, and continue down to \(1\). For example,
with weights \(1,3,7\) the integers from \(0\) to \(11\) have the
following digit triples, written with the highest digit first.
\[
 \{0\}\times\{0,1\}\times\{0,1,2\},\quad
 \{(0,2,0)\},\quad
 \{1\}\times\{0\}\times\{0,1,2\},\quad
 \{1\}\times\{1\}\times\{0,1\}.
\]
This partition needs only the digits of the upper endpoint and of
the weights.

In general, for \(0\leq u<L\) and \(L>0\), divide \(L-1\) by the
largest remaining weight \(w_i\), obtaining quotient \(a\) and
remainder \(b\). A leading digit from \(0\) to \(a-1\) leaves
every remainder below \(w_i\) available. A leading digit \(a\)
leaves exactly the remainders through \(b\). Apply the same
rule to the lower places. The resulting products of integer
intervals are disjoint and exhaustive.

On an infinite progression we check that the displayed digits are
canonical. For the fourth term the row, highest place first, is
\[
 (M,M-\delta,M+1-\delta),\qquad
 M=\lceil h/2\rceil,\quad \delta=h\bmod2 .
\]
For the other terms we use the rows in Sections~\ref{digits}
and~\ref{contacts}.
A lower suffix represents a number below \(w_i\) precisely when
it is lexicographically smaller than the canonical row for \(w_i\),
provided its own shorter suffixes have passed the same test.
This follows by induction from division with remainder. It proves
canonicity using only affine comparisons.

To subtract one from a positive upper endpoint, decrease its
lowest nonzero digit by one and fill the lower places with the
digits of the corresponding weight minus one. If that weight itself
has zero units digit, apply the same rule recursively. Each
recursion uses fewer places. The checker verifies each required
digit is identically zero or at least one throughout the range.
Thus the partitions apply to every order in the progression
above its start.

\subsection{What a certificate proves}\label{certificates}

Let \(y_i\) be the digit of \(u\) at weight \(w_i\), and write
\(S_I=\sum_{i\in I}y_i\) for subsets of the first \(m-1\) places.
For a box the initial bounds on \(S_I\) are just sums of the
coordinate bounds. A binary tree refines the box. A branch
compares \(S_I\) to an integer \(a\) by taking the two cases
\(S_I\geq a\) and \(S_I\leq a-1\). On a progression the bound
\(a\) may be integer affine in \(n\).

When \(I,J\) are disjoint we have \(S_{I\cup J}=S_I+S_J\).
For instance, a lower bound for \(S_{I\cup J}\) minus an upper
bound for \(S_J\) is a lower bound for \(S_I\). The checker uses
only such additions and subtractions to deduce further bounds.
At each leaf it requires one of the following proofs.

\begin{enumerate}
\item A lower bound for a subset sum exceeds its upper bound.
This part of the box is empty.
\item Three subset sums have fixed values inconsistent with parity.
We describe this case below.
\item The leaf gives \(s\) and the integer carries
\(k_m,\ldots,k_2\), with \(k_m\geq-1\). Start with \(s\) times the
digits of \(x\). For each \(i\), add \(k_i\) at place \(i\)
and subtract \(k_i\) times the expansion of \(w_i\) in the lower
places. These operations preserve the weighted sum.
\end{enumerate}

In the third case the top count is \(z_m=sq+k_m\geq0\) and
the lower counts have the form \(z_i=s y_i+b_i\).
For every subset \(I\) of the lower places, including the empty
set, the checker verifies
\begin{equation}\label{leaf}
 s-h\leq s L_I+\sum_{i\in I}b_i,\qquad
 s U_I+\sum_{i\in I}b_i+z_m\leq h ,
\end{equation}
where \(L_I\leq S_I\leq U_I\) are the current bounds.
These inequalities imply \eqref{subsets} both with and without
the top place. Lemma~\ref{collision} therefore excludes every
candidate in the leaf.

For the parity test take two subsets \(I,J\) and their symmetric
difference \(I\mathbin{\triangle}J\). We have
\[
 S_I+S_J+S_{I\mathbin{\triangle}J}=2S_{I\cup J}.
\]
For example, on \(h=600n+8\), one leaf gives
\[
 y_1+y_2=624n+5,\qquad y_1+y_4=702n+8,\qquad y_2+y_4=322n+2 .
\]
Adding gives \(1648n+15\), which is odd. This leaf contains no
integer point. The same test occurs on three more progressions,
with remainders \(254,308,554\). It is a useful distinction
between a real cover and the integer cover needed here.

At every step a bound may be replaced by any valid consequence
of the recorded inequalities. Keeping a weaker bound can only
enlarge a region. We check a final affine inequality on a
half-line by comparing the slopes and the values at the start.
This suffices for every contradiction, every fixed sum in a parity
test, and every inequality in \eqref{leaf}.

\subsection{The arithmetic checks}\label{computation}

The programs read the tables in Section~\ref{digits} and
Table~\ref{eightslopes} from the archived \texttt{decreases.tex}.
Those tables are unchanged in this edition. The archived file can
also be replaced by this edition's source under the same name.
In the directory \texttt{seventh}, run
\begin{verbatim}
python3 -I -B formula.py 91 92 245 246
python3 -I -B replay.py
python3 -I -B consequences.py
\end{verbatim}
In the neighboring directory \texttt{eighth}, run
\begin{verbatim}
python3 -I -B contacts.py
python3 -I -B data8.py 94 95 4123 4124
python3 -I -B replay.py
python3 -I -B consequences.py
\end{verbatim}
The programs require Python 3.10 or later and a C++20 compiler
with signed 128-bit integers. The C++ programs propose trees.
The Python programs reconstruct the starting boxes, follow both
children of each split, and check each terminal condition using
integer arithmetic. At position eight the trees include the
individual additions of signed subset bounds, which the checker
replays. The checks on coefficients and signs use exact fractions.

Table~\ref{trees} gives the sizes of the calculations.
\begin{table}[htbp]
\centering
\(
\begin{array}{c|rr|rr}
 &\multicolumn{2}{c|}{\text{Individual orders}}
 &\multicolumn{2}{c}{\text{Progressions}}\\
 \text{Position}&\text{Boxes}&\text{Nodes}&\text{Boxes}&\text{Nodes}\\
 \hline
4&4\,791&14\,381&1\,200&3\,600\\
5&9\,577&96\,599&2\,400&24\,300\\
6&19\,145&590\,443&4\,800&151\,420\\
7&38\,259&2\,250\,519&9\,600&587\,270\\
8&118\,105&22\,897\,701&38\,400&7\,620\,356
\end{array}
\)
\caption{Initial boxes and total nodes in the minimality proofs, including leaves.}\label{trees}
\end{table}
For example, the last entry in Table~\ref{trees} includes \(3\,790\,978\) splits,
\(3\,342\,035\) collision witnesses, \(487\,339\) contradictory
pairs of bounds, and four parity contradictions. At each position
the admissibility search finds no solution to \eqref{budgets} at
\(X\), and both blocks pass the minimality checks. Induction using
Lemmas~\ref{collision} and~\ref{descending} proves that the values
with the indicated exceptions are the greedy terms for every
\(h\geq1\).

\section{Periods, coefficients, and signs}\label{effects}

\subsection{Periods of the values}\label{periods}

\begin{proof}[Completion of the proof of Theorem~\ref{formula}]
In a row of affine digits only the highest place contributes to the
leading coefficient. The successive leading coefficients through
position six are
\[
 1,\quad1,\quad1,\quad\frac12,\quad\frac13,\quad\frac8{45}.
\]
For \(h\bmod30\in E\), multiply \(8/45\) first by \(115/300\)
and then by \(212/600\). Outside \(E\) the factors are \(112/300\)
and \(234/600\). These products give the two rows of the theorem.
To obtain all coefficients on \(h=600n+R\), replace each digit
\(an+b\) by \((a/600)h+b-aR/600\) and expand the dot products.
Comparison of the rational coefficient lists gives 135 distinct
sextics and 350 distinct polynomials of degree seven.

For the period we give an argument using only the slopes. If
\(p\) is an eventual period, the constituent polynomials at \(h\)
and \(h+p\) agree as polynomials in the same variable. Indeed,
each agrees with the polynomial for \(h\bmod p\) on an infinite
progression. For both positions, the leading coefficients force
\(30\mid p\), since no nonzero shift modulo 30 preserves \(E\).
To check the last assertion it suffices to try the shifts
\(6,10,15\), one for each prime divisor of 30.

Consider position seven. A shift by \(p\) preserves the lower
constituents and the digit slopes. Hence equality of the two
sextics would make a constant linear combination of the lower
constituents zero. Their degrees are distinct, so all the constants
vanish. The corresponding affine digits therefore agree as
polynomials. Evaluating one digit at \(h\) and \(h+p\) shows
that its slope times \(p\) is an integer. Outside \(E\) the slope
\(112/300\) forces \(75\mid p\), and on \(E\) the slope \(5/300\)
forces \(60\mid p\). Thus \(300\mid p\), and \eqref{seventh}
shows that 300 is a period.

At position eight we first show that \(300\mid p\).
Write the constituent on class \(R\bmod600\) as
\(Q_R(h)=C_8(R)h^7+B_R h^6+\cdots\).
On steps that remain outside \(E\), the coefficient of \(h^6\)
in \(Q_{R+1}(h+1)-Q_R(h)\) is
\begin{equation}\label{secondary}
 7C_8(R)+B_{R+1}-B_R .
\end{equation}
The subscripts are read modulo 600. Table~\ref{negative} lists
all the negative values of \eqref{secondary}, scaled by 84375.
The least positive scaled value is 539 and none is zero.
\begin{table}[htbp]
\centering
\(
\begin{array}{c|r}
 R\bmod300 & 84375(7C_8(R)+B_{R+1}-B_R)\\
 \hline
23,109,173 & -5061\\
58,88,208,238 & -2464\\
73,103,253 & -9156\\
223 & -14756
\end{array}
\)
\caption{The eleven classes where the second coefficient forces a decrease.}\label{negative}
\end{table}
One can check Table~\ref{negative} by retaining only the top two coefficients
in each dot product. More explicitly, if
\(W_i=C_i h^{i-1}+B_i' h^{i-2}+\cdots\) on the chosen class,
and the first two descending digits of \(W_{i+1}\) are
\(ah+b,ch+d\), then
\[
 C_{i+1}=a C_i,\qquad B_{i+1}'=aB_i'+bC_i+cC_{i-1}.
\]
Start with \(C_1=C_2=B_2'=1\) and use \(B_8'=B_R\).
On the remaining steps the coefficient of \(h^7\) in the difference
is \(-457/253125\) on entering \(E\) and \(457/253125\) on
leaving it.

The eventual signs at position eight therefore have period 300
with 61 negative signs per period. Any period of the values in
the quasipolynomial sense gives a period of these signs, since
all the difference polynomials are nonzero. The density in lowest
terms is \(61/300\), so \(300\mid p\). Now all the lower constituents
are preserved. The same argument with distinct degrees applied
to the digit of slope \(265/600\) on \(E\) gives \(120\mid p\).
Consequently \(600\mid p\). Section~\ref{contacts} gives the
reverse bound.

Finally, Table~\ref{boundary} shows the last exception in each column.
\begin{table}[htbp]
\centering
\(
\begin{array}{c|rr}
 & i=7,\ h=91&i=8,\ h=4123\\
 \hline
 \gamma_i(h)&40\,331\,906\,156&526\,808\,434\,662\,001\,675\,901\,385\\
 W_i(h)&40\,367\,109\,492&526\,808\,434\,758\,383\,564\,165\,450
\end{array}
\)
\caption{Actual values and polynomial continuations at the last exceptions.}\label{boundary}
\end{table}
A constituent of any other eventual formula through such an
order agrees with the corresponding polynomial continuation on
an infinite arithmetic progression. The two polynomials are
therefore identical. Their common value at the exceptional order
is wrong, so no change of period can lower either threshold.
\end{proof}

\subsection{The first occurrence of each sign}\label{signs}

\begin{proof}[Proof of Theorem~\ref{descent}]
We have determined the eventual signs at position eight. At
position seven, the sign is eventually negative on \(E\).
On steps entering \(E\) it is positive, and in the remaining
classes we check the sign directly. To locate all the first
occurrences we use the following uniform test.

Let \(P_R\) denote the constituent of the term in question
on class \(R\bmod m\). For positions two through six take
\((m,H)=(300,11)\) and prescribe a positive sign in every class.
At position seven take \((300,276)\) and prescribe a negative
sign exactly when \(R\bmod30\in E\). At position eight take
\((600,4124)\) and prescribe a negative sign exactly on entering
\(E\) or when \(R\equiv d\pmod{300}\) for some \(d\in D\).

Let \(L\) be the least integer at least \(H\) congruent to \(R\)
modulo \(m\). Let \(\epsilon_R\) be the prescribed sign, positive
on all unlisted classes. Expand
\[
 \epsilon_R\bigl(P_{R+1}(L+1+t)-P_R(L+t)\bigr)
\]
using subscripts modulo \(m\). For \(P(h)=\sum_j p_j h^j\)
the coefficient of \(t^i\) in \(P(L+t)\) is
\(\sum_{j\geq i}\binom{j}{i}p_j L^{j-i}\).
In every expansion the constant coefficient is positive and all
other coefficients are nonnegative. Taking \(t=0,m,2m,\ldots\)
proves the signs on the entire progression.

Direct comparison at the positive orders below \(H\) gives
exactly the lists in the theorem, with no equalities. At position
seven the step from 275 to 276 goes up even though \(275\bmod30\)
belongs to \(E\). At position eight the last step to disagree
with the eventual rule starts at \(3508-300=3208\). The two
sign patterns therefore start at 276 and 3209, respectively.
\end{proof}

\section{Verification and acknowledgment}\label{thanks}
The \href{https://doi.org/10.5281/zenodo.25441056}{verification
archive (Zenodo 25441056)} supplies the inputs and programs for
Section~\ref{computation}. The certificates at seven and eight
use exact integer and rational arithmetic. The separate Lean
archive \cite{lean} covers earlier results through position six.

OpenAI Codex assisted with the arguments, computations, code and
writing. The author directed the research, reviewed the code and
takes responsibility for the manuscript.

\bigskip
\noindent
2020 Mathematics Subject Classification: Primary 11B13, Secondary 11B75.

\noindent
Keywords: \(B_h\) set, greedy algorithm, quasipolynomial, Sidon set.

\medskip
\noindent
(Concerned with sequences \seqnum{A000012}, \seqnum{A002061},
\seqnum{A020725}, \seqnum{A025582},\\
\seqnum{A365515}, \seqnum{A369817},
\seqnum{A369818}, and \seqnum{A369819}.)
\end{document}